\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[margin=1.15in]{geometry}
\usepackage[indent]{parskip}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={The refined homological Orlov conjecture for hyper-Kahler varieties},pdfauthor={Mikoto Misaka}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{conj}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\cP}{\mathcal P}
\newcommand{\cO}{\mathcal O}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\NS}{\mathrm{NS}}
\newcommand{\N}{\mathrm N}
\newcommand{\Pic}{\mathrm{Pic}}
\newcommand{\Db}{\mathrm{D}^{\mathrm b}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\td}{\operatorname{td}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\so}{\mathfrak{so}}
\newcommand{\g}{\mathfrak g}
\newcommand{\tH}{\widetilde H}
\newcommand{\SH}{\mathrm{SH}}
\newcommand{\hhom}{\mathfrak h_{\mathrm{hom}}}
\newcommand{\hch}{\mathfrak h}
\newcommand{\et}{\mathrm{\acute et}}

\title[The refined homological Orlov conjecture]{The refined homological Orlov conjecture\\ for hyper-K\"ahler varieties}
\author{Mikoto Misaka}
\email{bilibili.misaka04@gmail.com}
\date{December 24, 2026}
\subjclass[2020]{Primary 14F08, 14C15; Secondary 14J42, 14C30}
\keywords{Hyper-K\"ahler varieties, derived equivalences, Orlov's conjecture, LLV algebra, motives}

\begin{document}

\begin{abstract}
Orlov conjectured that the kernel of a derived equivalence between smooth projective varieties can be twisted by line bundles on the two factors in such a way that the middle component of its Mukai vector is an isomorphism of rational Chow motives.
This is known to fail in every dimension at least three.
We prove that it holds modulo homological equivalence for every derived equivalence between hyper-K\"ahler varieties, of any deformation type.
The suitable twists are generic: they form the complement of a hypersurface in the space of pairs of divisor classes.
The line bundles can be chosen ample, and defined over any subfield of $\C$ over which the varieties and the kernel are defined.
If one of the two varieties has finite-dimensional Chow motive in the sense of Kimura, the same correspondences are isomorphisms of Chow motives.
This proves the refined conjecture, for instance, for all derived equivalences between a generalized Kummer variety and a smooth projective variety.
Combining our argument with recent work of Abuaf, we extend these results to stably holomorphically symplectic varieties, and obtain the refined conjecture for abelian varieties.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Orlov's refined conjecture}
Chow groups and singular cohomology have rational coefficients unless otherwise indicated.
Let $X$ and $Y$ be smooth projective varieties of dimension $d$ over a field of characteristic zero, and let $\Phi_{\cP}:\Db(X)\xrightarrow{\sim}\Db(Y)$ be a Fourier--Mukai equivalence with kernel $\cP\in\Db(X\times Y)$.
We write $p_X,p_Y$ for the projections of $X\times Y$ and
\[
v(\cP)=\ch(\cP)\,\sqrt{p_X^*\td_X\cdot p_Y^*\td_Y} =\sum_{a=0}^{2d}v_a(\cP),\qquad v_a(\cP)\in\CH^a(X\times Y),
\]
for the Mukai vector of $\cP$.
Its middle component $v_d(\cP)$ is a morphism $\hch(X)\to\hch(Y)$ of rational Chow motives.
More generally, line bundles $L$ on $X$ and $M$ on $Y$ give rise to a morphism
\[
Z_{L,M}:=v_d\bigl(p_X^*L\otimes\cP\otimes p_Y^*M\bigr):\hch(X)\longrightarrow\hch(Y).
\]
Orlov conjectured that derived equivalent varieties have isomorphic rational Chow motives, and proposed the following refinement.
It is Conjecture~3 in the arXiv version of \cite{Orl05}, and is cited in \cite{MTY} as Conjecture~2 of the published version.

\begin{conj}[Orlov]\label{conj:orlov}
There are line bundles $L$ on $X$ and $M$ on $Y$ such that $Z_{L,M}:\hch(X)\to\hch(Y)$ is an isomorphism.
\end{conj}

Ma, Tu and Yang \cite[Theorems~1.3 and~1.4]{MTY} proved Conjecture~\ref{conj:orlov} for surfaces and disproved it in every dimension $d\ge3$.
In their examples $X$ and $Y$ have isomorphic motives, but no twist of the given kernel induces an isomorphism, and this failure is already visible on $H^2$; see Example~\ref{ex:MTY}.
One is thus led to ask for which classes of varieties the refined conjecture holds, and first of all whether it holds modulo homological equivalence.
We answer this question for hyper-K\"ahler varieties.

\subsection{Main results}\label{ss:results}
A \emph{hyper-K\"ahler variety} is an irreducible holomorphic symplectic variety that is smooth and projective over $\C$.
We work in the following setting.
\begin{equation}\label{eq:setting}
\parbox{0.86\textwidth}{$K$ is a subfield of $\C$; $X$ and $Y$ are smooth, projective and geometrically integral varieties of dimension $d$ over $K$; and $\cP\in\Db(X\times Y)$ is an object whose base change to $\C$ is the kernel of an equivalence $\Db(X_\C)\simeq\Db(Y_\C)$.} \tag{$\star$}
\end{equation}
Put $H^i(X)=H^i(X_\C,\Q)$ and $H(X)=\bigoplus_iH^i(X)$.
Homological equivalence is defined by this cohomology, and $\hhom(X)$ denotes the rational homological motive of $X$ over $K$.
Let $\N(X)\subset H^2(X)$ be the $\Q$-subspace spanned by the first Chern classes of line bundles defined over $K$; for $K=\C$ this is $\NS(X)_\Q$.
For $(\ell,m)\in\N(X)\times\N(Y)$ let
\begin{equation}\label{eq:zeta}
\zeta_{\ell,m}\in H^{2d}(X_\C\times Y_\C,\Q)
\end{equation}
be the component of degree $2d$ of $\cl(v(\cP))\cdot e^{p_X^*\ell+p_Y^*m}$.
If $\ell=c_1(L)$ and $m=c_1(M)$, this is the class of $Z_{L,M}$.
We call $(\ell,m)$ a \emph{good pair} for $\cP$ if $\zeta_{\ell,m}$ induces an isomorphism $H(X)\to H(Y)$.

\begin{theorem}\label{thm:main}
In the setting \eqref{eq:setting}, suppose that $X_\C$ and $Y_\C$ are hyper-K\"ahler.
\begin{enumerate}
\item The good pairs form the complement in $\N(X)\times\N(Y)$ of the zero locus of a nonzero polynomial of degree at most $d\cdot\dim_\Q H(X)$.
\item For every ample line bundle $L_0$ on $X$ there are $t\in\{1,2,3\}$ and an ample line bundle $M$ on $Y$, defined over $K$, such that, with $L=L_0^{\otimes t}$,
\[
Z_{L,M}:\hhom(X)\xrightarrow{\ \sim\ }\hhom(Y)
\]
is an isomorphism of rational homological motives over $K$.
In particular, it induces $\operatorname{Gal}(\overline K/K)$-equivariant isomorphisms $H^i_{\et}(X_{\overline K},\Q_\ell)\simeq H^i_{\et}(Y_{\overline K},\Q_\ell)$ for all $i$ and all primes $\ell$.
\item Suppose that the Chow motive of $X_\C$ or of $Y_\C$ is finite-dimensional in the sense of Kimura.
Then $Z_{L,M}:\hch(X)\to\hch(Y)$ is an isomorphism of rational Chow motives over $K$ for all line bundles $L$ and $M$ over $K$ such that $(c_1(L),c_1(M))$ is a good pair.
\end{enumerate}
\end{theorem}

Part~(2) is Conjecture~\ref{conj:orlov} modulo homological equivalence.
It is a statement about the given kernel, and not merely about the existence of some correspondence between $X$ and $Y$.
A twist is needed in general: for the spherical twist along the structure sheaf of a K3 surface, the middle component of the original kernel vanishes on $H^0$ and $H^4$; see Example~\ref{ex:K3}.
Part~(3) has the following unconditional consequences.

\begin{cor}\label{cor:chow}
Let $X$ be one of the following hyper-K\"ahler varieties:
\begin{enumerate}
\item a generalized Kummer variety $K_n(A)$ of a complex abelian surface $A$;
\item an O'Grady resolution $\widetilde K_v(A,H)$ of dimension six, where $A$ is a complex abelian surface, $v=2v_0$ with $v_0$ primitive, effective and of square $2$, and $H$ is a $v$-generic polarization;
\item a smooth projective moduli space of stable sheaves on a complex projective K3 surface whose Chow motive is finite-dimensional, for example on a Kummer surface.
\end{enumerate}
Then Conjecture~\ref{conj:orlov} holds for every equivalence $\Db(X)\simeq\Db(Y)$ with $Y$ smooth and projective.
\end{cor}

In Section~\ref{sec:extensions} we extend Theorem~\ref{thm:main} to stably holomorphically symplectic varieties, and deduce Conjecture~\ref{conj:orlov} for abelian varieties (Theorem~\ref{thm:SHS} and Corollary~\ref{cor:abelian}).

\subsection{Method and relation to other work}\label{ss:relation}
Let $F:H(X)\to H(Y)$ be the cohomological transform defined by $\cP$.
It does not respect the grading in general, and the middle component of the kernel acts as its degree-preserving part.
Taelman \cite{Tae23} proved that the Looijenga--Lunts--Verbitsky (LLV) Lie algebra is a derived invariant, and deduced that derived equivalent hyper-K\"ahler varieties have isomorphic rational Hodge structures in every degree.
For this he composes $F$ with an element of a spin group, and it is not known whether that element is algebraic.
We compose $F$ only with exponentials of divisor classes.
This suffices to make $F$ compatible with the filtrations by degree; its degree-preserving part is then the associated graded map, and hence invertible.

Abuaf \cite{Abu26} had previously carried out a closely related argument in greater generality.
For derived equivalent \emph{stably holomorphically symplectic} varieties he finds rational divisor classes $\ell$ and $m$ such that $e^mFe^\ell$ preserves the line spanned by the unit and does not raise degrees.
He shows that its degree-preserving part is, up to a scalar, an isomorphism of homological motives compatible with cup products.
In particular, he proves the multiplicative homological Orlov conjecture for all hyper-K\"ahler varieties; for varieties of $K3^{[n]}$-type this is due to Maulik, Shen and Yin \cite[Theorem~0.4]{MSY}.
In our terminology, the existence of a good pair of rational classes is therefore contained in \cite{Abu26}.

The present paper is concerned with what lies between this statement and Orlov's conjecture.
We pass from one rational good pair to actual line bundles, and show that good pairs are generic.
We prove that the line bundles can be defined over the field of definition of the kernel.
Finally, we lift the correspondences $Z_{L,M}$ themselves to isomorphisms of Chow motives when just one of the two motives is finite-dimensional.
For hyper-K\"ahler varieties we also give a short proof that good pairs exist.
It uses only \cite{Tae23} and the signature of the Beauville--Bogomolov--Fujiki form, and it yields the bound $t\le3$ in Theorem~\ref{thm:main}(2).
Neither the Hodge conjecture nor the standard conjectures are used.
The arguments are restricted to characteristic zero.

\subsection{Organization and conventions}
Section~\ref{sec:prelim} recalls the action of kernels on cohomology and Taelman's theorem.
Theorem~\ref{thm:main} and Corollary~\ref{cor:chow} are proved in Section~\ref{sec:proof}.
Section~\ref{sec:extensions} contains examples and the extension to stably holomorphically symplectic varieties.

Derived equivalent smooth projective varieties have the same dimension, as one sees from their Serre functors.
A smooth projective variety that is derived equivalent to a hyper-K\"ahler variety is itself hyper-K\"ahler \cite{HNW}.
References to \cite{Tae23} follow the numbering of the published version, which differs from that of the arXiv version in Section~4.

\section{Kernels, cohomology and the LLV algebra}\label{sec:prelim}

\subsection{Twisted kernels and their action}\label{ss:twists}
In the setting \eqref{eq:setting}, the class $\cl(v(\cP))$ induces an isomorphism
\[
F:H(X)\xrightarrow{\ \sim\ }H(Y),
\]
which does not preserve the grading in general.
For $u\in H^2$ we also write $e^u$ for the operator of multiplication by $\exp(u)$.
By the projection formula, $\cl(v(\cP))\cdot e^{p_X^*\ell+p_Y^*m}$ acts as
\begin{equation}\label{eq:twist}
F_{\ell,m}:=e^m\circ F\circ e^\ell .
\end{equation}
A class of degree $2a$ on $X\times Y$ changes the cohomological degree by $2(a-d)$.
Hence the class $\zeta_{\ell,m}$ of \eqref{eq:zeta} acts as the degree-preserving part of $F_{\ell,m}$:
\begin{equation}\label{eq:diag}
(\zeta_{\ell,m})_*|_{H^i(X)}=\pr_i\circ F_{\ell,m}|_{H^i(X)} \qquad(0\le i\le 2d).
\end{equation}

We shall use twists for which the image of the unit is again a multiple of the unit.
For a line bundle $L$ on $X$ consider the cycle
\begin{equation}\label{eq:xi}
\xi_L:=p_{Y*}\bigl(v(\cP)\cdot p_X^*\exp(c_1(L))\bigr) =a_L[Y]+D_L+\cdots\ \in\CH^*(Y),
\end{equation}
where $a_L\in\Q$, $D_L\in\CH^1(Y)=\Pic(Y)_\Q$, and the omitted terms have codimension at least two.
Its cohomology class is $F(e^{c_1(L)})$.
If $a_L\neq0$, we put
\begin{equation}\label{eq:mL}
m_L:=-\frac{\cl(D_L)}{a_L}\in\N(Y).
\end{equation}
This is the only class $m\in H^2(Y)$ such that the component of $e^mF(e^{c_1(L)})$ in $H^2(Y)$ vanishes.
Since $L$ and $\cP$ are defined over $K$, so are $\xi_L$ and $D_L$, and therefore $m_L$ does lie in $\N(Y)$.

\subsection{The extended Mukai space}\label{ss:mukai}
Let $W$ be a hyper-K\"ahler variety of dimension $2n$.
Denote by $b_W$ its Beauville--Bogomolov--Fujiki form, and put $q_W(u)=b_W(u,u)$.
On the space
\[
\tH_W=\Q\alpha_W\oplus H^2(W)\oplus\Q\beta_W
\]
we consider the bilinear form that extends $b_W$, for which $\alpha_W$ and $\beta_W$ are isotropic and orthogonal to $H^2(W)$, and $b_W(\alpha_W,\beta_W)=-1$.
We give $\tH_W$ the Hodge structure of weight zero in which $\alpha_W$ and $\beta_W$ have type $(0,0)$ and the middle summand is $H^2(W)(1)$.
Let $\widetilde h_W$ act on the three summands by $-2$, $0$ and $2$, respectively, and let $h_W$ act on $H^i(W)$ by $i-2n$.

For $u\in H^2(W)$ let $e_u$ be the operator of cup product with $u$.
The LLV algebra $\g(W)\subset\operatorname{End}H(W)$ is the Lie algebra generated by the $\mathfrak{sl}_2$-triples $(e_u,h_W,f_u)$ for all $u$ such that $e_u$ has the hard Lefschetz property.
By a theorem of Looijenga--Lunts and Verbitsky \cite[Theorem~3.1]{Tae23}, there is a unique isomorphism of graded Lie algebras
\[
\iota_W:\so(\tH_W)\xrightarrow{\ \sim\ }\g(W) \qquad\text{with}\qquad \iota_W(E_u)=e_u\quad(u\in H^2(W)),
\]
where $E_u(\alpha_W)=u$, $E_u(x)=b_W(u,x)\beta_W$ for $x\in H^2(W)$, and $E_u(\beta_W)=0$.
It maps $\widetilde h_W$ to $h_W$.
The isometry $B_u:=\exp(E_u)$ of $\tH_W$ is given by
\begin{equation}\label{eq:Bfield}
B_u(r\alpha_W+x+s\beta_W)= r\alpha_W+(x+ru)+\Bigl(s+b_W(x,u)+\tfrac r2q_W(u)\Bigr)\beta_W .
\end{equation}
It corresponds to multiplication by $e^u$ on $H(W)$ \cite[Proposition~3.2]{Tae23}, so that $\iota_W\circ\Ad(B_u)=\Ad(e^u)\circ\iota_W$.

Let $\SH(W)\subset H(W)$ be the subalgebra generated by $H^2(W)$.
It is an irreducible $\g(W)$-module, and there is a unique $\g(W)$-equivariant embedding
\[
\Psi_W:\SH(W)\hookrightarrow\Sym^n\tH_W\qquad\text{with}\qquad \Psi_W(1)=\frac{\alpha_W^n}{n!};
\]
see \cite[Lemma~3.4 and Proposition~3.5]{Tae23}.
By equivariance, $\Psi_W(z)=E_z(\alpha_W^n/n!)=\alpha_W^{n-1}z/(n-1)!$ for $z\in H^2(W)$.

\subsection{Taelman's theorem}
The following proposition collects the results of \cite{Tae23} that we need.
It involves no assumption on the deformation type or on the parity of $n$ or $b_2$.

\begin{prop}[Taelman]\label{prop:taelman}
Let $X$ and $Y$ be hyper-K\"ahler varieties of dimension $2n$, and let $F:H(X)\to H(Y)$ be the cohomological transform of an equivalence $\Db(X)\simeq\Db(Y)$.
There are a rational Hodge similitude $g:\tH_X\xrightarrow{\sim}\tH_Y$ and a scalar $\lambda\in\Q^\times$ such that
\begin{equation}\label{eq:SH}
F(\SH(X))=\SH(Y),\qquad \Psi_Y\circ F|_{\SH(X)}=\lambda\,\Sym^n(g)\circ\Psi_X ,
\end{equation}
and such that, on the full LLV algebras,
\begin{equation}\label{eq:Ad}
\Ad(F)\circ\iota_X=\iota_Y\circ\Ad(g):\so(\tH_X)\longrightarrow\g(Y).
\end{equation}
\end{prop}
\begin{proof}
The equality $F\g(X)F^{-1}=\g(Y)$ is \cite[Theorem~A]{Tae23}, and the existence of $g$ and $\lambda$ satisfying \eqref{eq:SH} is \cite[Theorem~4.6 and Proposition~4.9]{Tae23}.
By \eqref{eq:SH}, the two sides of \eqref{eq:Ad} agree after restriction to $\SH(Y)$.
Since $b_2(Y)\ge3$, the Lie algebra $\g(Y)\simeq\so(\tH_Y)$ is simple.
It acts nontrivially on $\SH(Y)$, hence faithfully, and \eqref{eq:Ad} follows.
\end{proof}

\section{Proof of the main theorem}\label{sec:proof}

The proof has three steps.
We first construct a rational good pair for hyper-K\"ahler varieties.
We then show, for arbitrary varieties, that the existence of one good pair implies that good pairs are generic.
Finally, we pass from cohomology to motives.

\subsection{A rational good pair}\label{ss:rational}
In this subsection $X_\C$ and $Y_\C$ are hyper-K\"ahler of dimension $d=2n$.
We write $\tH_X$, $\iota_X$, $\Psi_X$ for the objects attached to $X_\C$ in Section~\ref{ss:mukai}, and similarly for $Y$, and let $g$ and $\lambda$ be as in Proposition~\ref{prop:taelman}.

\begin{lemma}\label{lem:normalize}
Let $H\in\NS(X_\C)$ be ample.
There is $t\in\{1,2,3\}$ such that
\begin{equation}\label{eq:rxs}
gB_{tH}(\alpha_X)=r\alpha_Y+x+s\beta_Y\qquad(r,s\in\Q,\ x\in H^2(Y))
\end{equation}
with $r\ne0$.
For such $t$, the similitude $G:=B_{-x/r}\circ g\circ B_{tH}$ satisfies $G(\alpha_X)=r\alpha_Y$.
\end{lemma}
\begin{proof}
Let $\nu\in\Q^\times$ be the similitude factor of $g$, and put $w=g^{-1}(\beta_Y)$.
The coefficient of $\alpha_Y$ in $gB_{tH}(\alpha_X)$ is
\[
r(t)=-b_Y\bigl(gB_{tH}(\alpha_X),\beta_Y\bigr) =-\nu\, b_X\bigl(\alpha_X+tH+\tfrac{t^2}2q_X(H)\beta_X,\;w\bigr),
\]
a polynomial in $t$ of degree at most two.
If it vanished for $t=1,2,3$, it would be identically zero.
As $q_X(H)>0$, the vector $w$ would then be orthogonal to $\alpha_X$, $H$ and $\beta_X$.
The first and the last condition give $w\in H^2(X)$.
Since $g$ is a Hodge similitude, $w$ is of type $(1,1)$, and therefore $w\in\NS(X_\C)_\Q\cap H^\perp$.
But $b_X$ is negative definite on this space, whereas $w$ is nonzero and isotropic.
This contradiction proves the first assertion.

The vector \eqref{eq:rxs} is isotropic, that is, $q_Y(x)=2rs$.
By \eqref{eq:Bfield}, the operator $B_{-x/r}$ maps it to $r\alpha_Y+s'\beta_Y$ with $s'=s-q_Y(x)/r+q_Y(x)/(2r)=0$.
\end{proof}

\begin{lemma}\label{lem:parabolic}
Let $G:\tH_X\to\tH_Y$ be a similitude with $G(\Q\alpha_X)=\Q\alpha_Y$.
Then $U:=G\widetilde h_XG^{-1}-\widetilde h_Y$ belongs to $\so(\tH_Y)$ and is homogeneous of degree $-2$.
\end{lemma}
\begin{proof}
Conjugation by a similitude maps $\so(\tH_X)$ to $\so(\tH_Y)$, so $U\in\so(\tH_Y)$.
Since $G$ also maps $\alpha_X^\perp$ onto $\alpha_Y^\perp$, it respects the flags $\Q\alpha\subset\Q\alpha\oplus H^2\subset\tH$.
On the successive quotients of both flags $\widetilde h$ acts by the scalars $-2,0,2$.
Hence $U$ is strictly upper triangular, and is a sum of components of degree $-2$ and $-4$.
The component of degree $-4$ maps $\beta_Y$ to $c\,\alpha_Y$ for some $c\in\Q$, and $0=b_Y(U\beta_Y,\beta_Y)=-c$.
\end{proof}

\begin{lemma}\label{lem:filter}
Let $T:H(X)\to H(Y)$ be a linear isomorphism such that $Th_XT^{-1}=h_Y+N$, where $N$ is a sum of operators of negative degree.
Then neither $T$ nor $T^{-1}$ raises degrees, and $\pr_i\circ T|_{H^i(X)}:H^i(X)\to H^i(Y)$ is an isomorphism for every $i$.
\end{lemma}
\begin{proof}
Let $0\ne v\in H^i(X)$, and let $w_j\in H^j(Y)$ be the nonzero component of highest degree of $T(v)$.
Comparing the components of degree $j$ in $(h_Y+N)T(v)=(i-d)T(v)$ gives $(j-d)w_j=(i-d)w_j$, so $j=i$.
Decomposing an arbitrary nonzero $v\in H(X)$ into homogeneous components, we see that $v$ and $T(v)$ have the same highest degree.
Thus $T$ and $T^{-1}$ respect the filtrations by the subspaces $\bigoplus_{j\le i}H^j$, and $\pr_i\circ T|_{H^i(X)}$ is the induced map between the associated graded pieces.
\end{proof}

\begin{prop}\label{prop:rational}
Let $L_0$ be an ample line bundle on $X$.
There is $t\in\{1,2,3\}$ such that $L:=L_0^{\otimes t}$ has the following properties.
The number $a_L$ of \eqref{eq:xi} is nonzero, and $(c_1(L),m_L)\in\N(X)\times\N(Y)$ is a good pair.
The operator $T:=F_{c_1(L),m_L}$ of \eqref{eq:twist} satisfies $T(1_X)=a_L1_Y$, and neither $T$ nor $T^{-1}$ raises degrees.
\end{prop}
\begin{proof}
Put $H=c_1(L_0)$, and let $t,r,x,s$ and $G$ be as in Lemma~\ref{lem:normalize}.
By \eqref{eq:SH} and \eqref{eq:rxs},
\[
\Psi_Y\bigl(F(e^{tH})\bigr)=\frac\lambda{n!}(r\alpha_Y+x+s\beta_Y)^n =\lambda r^n\,\frac{\alpha_Y^n}{n!} +\lambda r^{n-1}\,\frac{\alpha_Y^{n-1}x}{(n-1)!}+\cdots,
\]
where the omitted terms have higher degree.
As $F(e^{tH})=\cl(\xi_L)$, the description of $\Psi_Y$ in degrees $0$ and $2$ gives $a_L=\lambda r^n\neq0$ and $\cl(D_L)=\lambda r^{n-1}x$.
Therefore $m_L=-x/r$.

By \eqref{eq:Ad} and the compatibility of $B_u$ with $e^u$, we have $\Ad(T)\circ\iota_X=\iota_Y\circ\Ad(G)$.
Evaluating at $\widetilde h_X$ and using Lemma~\ref{lem:parabolic}, we obtain $Th_XT^{-1}=h_Y+\iota_Y(U)$, where $\iota_Y(U)$ is homogeneous of degree $-2$ because $\iota_Y$ is graded.
Lemma~\ref{lem:filter} and \eqref{eq:diag} now show that $(c_1(L),m_L)$ is a good pair, and that $T$ and $T^{-1}$ do not raise degrees.
Finally, $\Psi_Y(T(1_X))=\lambda\,G(\alpha_X)^n/n!=\lambda r^n\,\Psi_Y(1_Y)$, that is, $T(1_X)=a_L1_Y$.
\end{proof}

\subsection{Good pairs are generic}\label{ss:generic}
We return to the general setting \eqref{eq:setting}; here $X_\C$ and $Y_\C$ need not be hyper-K\"ahler.

\begin{lemma}\label{lem:dense}
Let $W$ be a smooth projective variety over $K$.
The first Chern classes of ample line bundles over $K$ are Zariski dense in the $\Q$-vector space $\N(W)$.
\end{lemma}
\begin{proof}
Let $A$ be an ample line bundle over $K$, and let $L_1,\dots,L_\rho$ be line bundles over $K$ whose classes form a basis of $\N(W)$.
Let $f$ be a polynomial function of degree $\delta$ on $\N(W)$ that vanishes at all ample classes.
For $N\gg0$ the line bundles $A^{\otimes N}\otimes L_1^{\otimes k_1}\otimes\cdots\otimes L_\rho^{\otimes k_\rho}$ with $0\le k_j\le\delta$ are all ample.
Hence $f$ defines a polynomial of degree at most $\delta$ in $(k_1,\dots,k_\rho)$ that vanishes on $\{0,\dots,\delta\}^\rho$.
Such a polynomial is zero, and therefore $f=0$.
\end{proof}

\begin{prop}\label{prop:open}
In the setting \eqref{eq:setting}, suppose that there is a good pair $(\ell_0,m_0)\in\N(X)\times\N(Y)$.
\begin{enumerate}
\item The good pairs form the complement in $\N(X)\times\N(Y)$ of the zero locus of a nonzero polynomial of degree at most $d\cdot\dim_\Q H(X)$.
\item There is an ample line bundle $M$ on $Y$, defined over $K$, such that $(\ell_0,c_1(M))$ is a good pair.
\end{enumerate}
\end{prop}
\begin{proof}
Since a good pair exists, $\dim H^i(X)=\dim H^i(Y)$ for all $i$.
Choose bases of these spaces and put
\begin{equation}\label{eq:Delta}
\Delta_{\cP}(\ell,m)=\prod_{i=0}^{2d} \det\bigl(\pr_i\circ e^mFe^\ell|_{H^i(X)}\bigr),
\end{equation}
where empty determinants are equal to $1$.
By \eqref{eq:diag}, the pair $(\ell,m)$ is good if and only if $\Delta_{\cP}(\ell,m)\neq0$.
Because $\ell$ and $m$ are nilpotent, $\Delta_{\cP}$ is a polynomial function on $\N(X)\times\N(Y)$.
Only the terms $\frac{m^b}{b!}F\frac{\ell^a}{a!}$ with $a\le(2d-i)/2$ and $b\le i/2$ contribute to the $i$-th determinant, so the entries of the corresponding matrix have degree at most $d$.
This gives the bound on the degree of $\Delta_{\cP}$.
As $\Delta_{\cP}(\ell_0,m_0)\neq0$, this proves (1).
For the same reason $m\mapsto\Delta_{\cP}(\ell_0,m)$ is a nonzero polynomial on $\N(Y)$, and (2) follows from Lemma~\ref{lem:dense}.
\end{proof}

\begin{remark}\label{rem:effective}
The line bundles can be found effectively.
Suppose that $(c_1(L),m_L)$ is a good pair, and let $M_0$ be a line bundle with $c_1(M_0)=N_0m_L$ for some integer $N_0\ge1$.
The polynomial $z\mapsto\Delta_{\cP}(c_1(L),z\,c_1(M_0))$ has degree at most $d\cdot\dim_\Q H(X)$ and is nonzero at $z=1/N_0$.
Hence $(L,M_0^{\otimes k})$ gives a good pair for all but at most $d\cdot\dim_\Q H(X)$ integers $k$.
\end{remark}

\subsection{From cohomology to motives}\label{ss:motives}

\begin{lemma}\label{lem:inverse}
Let $X$ and $Y$ be smooth projective varieties of dimension $d$ over $K$, and let $Z\in\CH^d(X\times Y)$ be such that $Z_*:H(X)\to H(Y)$ is an isomorphism.
Then there is $W\in\CH^d(Y\times X)$ such that $\Delta_X-W\circ Z$ and $\Delta_Y-Z\circ W$ are homologically trivial.
In particular, $Z:\hhom(X)\to\hhom(Y)$ is an isomorphism.
\end{lemma}
\begin{proof}
By Poincar\'e duality, the transpose $Z^{\mathrm t}\in\CH^d(Y\times X)$ acts as the adjoint of $Z_*$, up to signs in odd degrees.
In particular, it acts invertibly, and so does $A=Z^{\mathrm t}\circ Z\in\CH^d(X\times X)$.
The characteristic polynomial $p(z)\in\Q[z]$ of $A_*$ on $H(X)$ therefore satisfies $p(0)\ne0$.
Put $Q(z)=-p(0)^{-1}\,(p(z)-p(0))/z$.
By the Cayley--Hamilton theorem $Q(A_*)A_*=\id$, so $W:=Q(A)\circ Z^{\mathrm t}$ satisfies $W_*Z_*=\id$, and hence also $Z_*W_*=\id$.
The assertion follows, since by the K\"unneth formula and Poincar\'e duality the cohomology class of a correspondence is determined by its action on cohomology.
\end{proof}

For Chow motives we use that finite-dimensionality in the sense of Kimura is stable under finite direct sums, direct summands, tensor products and Tate twists \cite{Kim}.

\begin{lemma}\label{lem:transfer}
Let $X$ and $Y$ be derived equivalent smooth projective complex varieties.
Then $\hch(X)$ is finite-dimensional if and only if $\hch(Y)$ is.
\end{lemma}
\begin{proof}
We follow an argument of \cite{Orl05}.
Let $\cP$ and $\mathcal Q$ be the kernels of an equivalence and of its inverse.
By the Grothendieck--Riemann--Roch theorem, $v(\mathcal Q)\circ v(\cP)=v(\cO_{\Delta_X})=\Delta_X$ in $\CH^*(X\times X)$.
The component of codimension $d$ of this identity reads $\sum_{a=0}^{2d}v_{2d-a}(\mathcal Q)\circ v_a(\cP)=\Delta_X$.
Hence $\hch(X)$ is a direct summand of $\bigoplus_{a=0}^{2d}\hch(Y)(a-d)$.
The roles of $X$ and $Y$ can be exchanged.
\end{proof}

\begin{lemma}\label{lem:kimura}
Let $X$, $Y$ and $Z$ be as in Lemma~\ref{lem:inverse}, and suppose that $\hch(X_\C)$ and $\hch(Y_\C)$ are finite-dimensional.
Then $Z:\hch(X)\to\hch(Y)$ is an isomorphism of Chow motives over $K$.
\end{lemma}
\begin{proof}
Let $W$ be as in Lemma~\ref{lem:inverse}.
The correspondences $R_X=\Delta_X-W\circ Z$ and $R_Y=\Delta_Y-Z\circ W$ are homologically trivial, hence numerically trivial.
By Kimura's nilpotence theorem \cite[Proposition~7.5]{Kim}, some power of each vanishes after base change to $\C$.
This power already vanishes over $K$, because $\CH^*(V)\to\CH^*(V_\C)$ is injective for every smooth projective variety $V$ over $K$.
To see this, let $\gamma$ be in the kernel.
Then $\gamma$ becomes zero over the function field of some smooth integral $K$-variety $S$, and after shrinking $S$ we have $\gamma\times S=0$ in $\CH^*(V\times S)$.
Restricting to a closed point $s\in S$ and pushing forward to $V$, we obtain $[\kappa(s):K]\,\gamma=0$.

Thus $R_X$ and $R_Y$ are nilpotent, and $W\circ Z=\Delta_X-R_X$ and $Z\circ W=\Delta_Y-R_Y$ are invertible.
It follows that $Z$ has a left and a right inverse.
\end{proof}

\subsection{End of the proof}\label{ss:end}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $L_0$ be an ample line bundle on $X$, and let $L=L_0^{\otimes t}$ with $t\in\{1,2,3\}$ be as in Proposition~\ref{prop:rational}.
Then $(c_1(L),m_L)$ is a good pair in $\N(X)\times\N(Y)$, and Proposition~\ref{prop:open}(1) gives (1).

By Proposition~\ref{prop:open}(2) there is an ample line bundle $M$ on $Y$ over $K$ such that $(c_1(L),c_1(M))$ is a good pair.
This means that $Z_{L,M}$ acts invertibly on cohomology, and it is an isomorphism of homological motives by Lemma~\ref{lem:inverse}.
Since $Z_{L,M}$ and its inverse $W$ are defined over $K$, the comparison theorem shows that they induce mutually inverse, Galois-equivariant maps on $\ell$-adic cohomology.
This proves (2).

In (3), the motives $\hch(X_\C)$ and $\hch(Y_\C)$ are both finite-dimensional by Lemma~\ref{lem:transfer}, and the assertion is Lemma~\ref{lem:kimura} for $Z=Z_{L,M}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:chow}]
The variety $Y$ is hyper-K\"ahler by \cite{HNW}.
By parts (2) and (3) of Theorem~\ref{thm:main}, it suffices to show that $\hch(X)$ is finite-dimensional.
For generalized Kummer varieties this is due to Xu \cite{Xu}; it also follows from the description of the motive by Fu, Tian and Vial \cite{FTV}.
For the varieties $\widetilde K_v(A,H)$ it is \cite[Corollary~1.2]{Flo23}.
In case (3), let $S$ be the K3 surface.
B\"ulles \cite{Bul} showed that $\hch(X)$ is a direct summand of a finite direct sum of Tate twists of motives of powers of $S$, so it is finite-dimensional if $\hch(S)$ is.
If $S$ is a Kummer surface, then $\hch(S)$ is a direct summand of the motive of a blow-up of an abelian surface, and is therefore finite-dimensional.
\end{proof}

\section{Examples and extensions}\label{sec:extensions}

\subsection{Two examples}
The first example shows that a twist is needed in general, and that the normalized pair of Proposition~\ref{prop:rational} need not be integral.
The second shows that Theorem~\ref{thm:main} does not extend to all varieties with trivial canonical bundle.

\begin{example}[A spherical twist on a K3 surface]\label{ex:K3}
Let $X=Y$ be a complex projective K3 surface, and let $\cP=\operatorname{Cone}(\cO_{X\times X}\to\cO_{\Delta_X})$ be the kernel of the spherical twist along $\cO_X$.
Here $n=1$ and $\tH_X=H(X)$, where $\alpha=1$ and $\beta$ is the class of a point.
The transform $F$ is the reflection in $v(\cO_X)=\alpha+\beta$, that is,
\[
F(\alpha)=-\beta,\qquad F(\beta)=-\alpha,\qquad F|_{H^2(X)}=\id .
\]
In particular, $v_2(\cP)$ acts as zero on $H^0$ and $H^4$, so $(0,0)$ is not a good pair.
Let $H$ be an ample class, put $q=H^2$, and take $\ell=aH$ and $m=cH$ with $a,c\in\Q$.
The degree-preserving part of $e^mFe^\ell$ is
\[
-\tfrac12a^2q\ \text{ on }H^0,\qquad x\mapsto x-ac\,(x\cdot H)\,H\ \text{ on }H^2,\qquad -\tfrac12c^2q\ \text{ on }H^4 .
\]
Its determinant on $H^2$ is $1-acq$, so the polynomial \eqref{eq:Delta} takes the values
\[
\Delta_{\cP}(aH,cH)=\tfrac14\,a^2c^2q^2\,(1-acq).
\]
Thus $(aH,cH)$ is good if and only if $ac\notin\{0,1/q\}$.
As $q\ge2$, all pairs of nonzero integers $a,c$ are good.
If $c_1(L)=aH$ with $a\ne0$, then $m_L=\frac{2}{aq}H$, which is not an integral class in general.
\end{example}

\begin{example}[Calabi--Yau threefolds]\label{ex:MTY}
In the threefold examples of \cite{MTY}, the equivalence is the composition of a spherical twist with the equivalence defined by a flop of Calabi--Yau threefolds.
By \cite[proof of Theorem~1.4]{MTY} there is a class $f\in\CH^1(X)$ that is not numerically trivial and satisfies $(Z_{L,M})_*f=0$ for all $L$ and $M$.
Hence $Z_{L,M}$ is never injective on $H^2(X)$, and there are no good pairs.
The examples of higher dimension are products of these with projective spaces, and the same holds for them.
\end{example}

\subsection{Stably holomorphically symplectic varieties}\label{ss:SHS}
Following Abuaf \cite{Abu26}, we call a smooth projective complex variety $X$ \emph{stably holomorphically symplectic} if $X\times S$ is holomorphic symplectic for some smooth projective variety $S$.
This class contains all holomorphic symplectic varieties and all abelian varieties, and it is stable under derived equivalence \cite[Proposition~3.3]{Abu26}.
In the proof of Theorem~\ref{thm:main}, the hyper-K\"ahler hypothesis was used only in Proposition~\ref{prop:rational}.
In the present generality, the existence of a good pair is provided by \cite{Abu26}.

\begin{theorem}\label{thm:SHS}
In the setting \eqref{eq:setting}, suppose that $X_\C$ is stably holomorphically symplectic.
Then the conclusions of Theorem~\ref{thm:main} hold, except that in \textup{(2)} the condition $t\in\{1,2,3\}$ is replaced by $t\ge1$.
\end{theorem}
\begin{proof}
We may assume that $d>0$.
Let $L_0$ be an ample line bundle on $X$ over $K$.
The proof of \cite[Theorem~2]{Abu26} provides an integer $t\ge1$ such that, for $L=L_0^{\otimes t}$, the component $a_L$ of $F(e^{c_1(L)})$ in $H^0(Y)$ is nonzero.
If $b\in H^2(Y)$ denotes $a_L^{-1}$ times the component of $F(e^{c_1(L)})$ in $H^2(Y)$, it also shows that neither $e^{-b}Fe^{c_1(L)}$ nor its inverse raises degrees.
The degree-preserving part of $e^{-b}Fe^{c_1(L)}$ is therefore an isomorphism.
By \eqref{eq:mL} we have $b=-m_L$, so $(c_1(L),m_L)$ is a good pair in $\N(X)\times\N(Y)$.
The rest of the argument is the same as in Section~\ref{ss:end}.
\end{proof}

\begin{cor}\label{cor:abelian}
Conjecture~\ref{conj:orlov} holds for every equivalence $\Db(X)\simeq\Db(Y)$ with $X$ a complex abelian variety and $Y$ smooth and projective.
\end{cor}
\begin{proof}
Abelian varieties are stably holomorphically symplectic, and their Chow motives are finite-dimensional \cite{Kim}.
The assertion follows from Theorem~\ref{thm:SHS}.
\end{proof}

\subsection{Compatibility with cup products}
The correspondences $Z_{L,M}$ need not respect the unit: for $\cP=\cO_{\Delta_X}[1]$ one has $Z_{L,M}=-\Delta_X$ for all $L$ and $M$.
One can therefore at most expect that a scalar multiple is multiplicative.
For the rational pair constructed in Section~\ref{ss:rational} this is a result of Abuaf.

\begin{prop}[{\cite[Proposition~3.10]{Abu26}}]\label{prop:mult}
Let $X$ and $Y$ be hyper-K\"ahler varieties, let $L$ be as in Proposition~\ref{prop:rational}, and let $T_0:H(X)\to H(Y)$ be the isomorphism induced by $\zeta_{c_1(L),m_L}$.
Then $a_L^{-1}T_0$ is an isomorphism of graded $\Q$-algebras and of Hodge structures.
\end{prop}
\begin{proof}
By Proposition~\ref{prop:rational}, the operator $T=F_{c_1(L),m_L}$ satisfies the hypotheses of \cite[Proposition~3.10]{Abu26}: it maps $1_X$ to $a_L1_Y$, and neither $T$ nor $T^{-1}$ raises degrees.
By \eqref{eq:diag}, $T_0$ is its degree-preserving part.
\end{proof}

\begin{remark}
For products with classes in $H^2$, the statement can be read off from the LLV algebra.
Let $G$ be as in Lemma~\ref{lem:normalize}, and let $G_0=\operatorname{diag}(r,A,s')$ be its degree-preserving part.
For $u\in H^2(X)$, the component of degree $2$ of $GE_uG^{-1}$ is $G_0E_uG_0^{-1}=E_{A(u)/r}$, and all other components have smaller degree.
Comparing the components of highest degree in $T\circ e_u=\iota_Y(GE_uG^{-1})\circ T$, we obtain
\[
T_0(u\cup v)=r^{-1}A(u)\cup T_0(v)\qquad(u\in H^2(X),\ v\in H(X)).
\]
In particular, $a_L^{-1}T_0$ restricts to an isomorphism of algebras $\SH(X)\simeq\SH(Y)$.
\end{remark}

\subsection*{AI disclosure}
LLMs was used to audit an earlier draft of this paper, to compare it with the literature, and to prepare the present text, including Lemma~\ref{lem:transfer}, Example~\ref{ex:K3}, Theorem~\ref{thm:SHS} and Corollary~\ref{cor:abelian}.

\bibliographystyle{amsalpha}
\bibliography{references}

@misc{Abu26,
  author       = {Abuaf, Roland},
  title        = {Derived invariance of holomorphic two-forms and homological motives of stably holomorphically symplectic varieties},
  howpublished = {Preprint, version 3},
  year         = {2026},
  eprint       = {2611.11708},
  archiveprefix = {arXiv},
  note         = {\href{https://arxiv.org/abs/2611.11708v3}{arXiv:2611.11708v3}}
}

@article{Bul,
  author  = {B{\"u}lles, Tim-Henrik},
  title   = {Motives of moduli spaces on {K3} surfaces and of special cubic fourfolds},
  journal = {Manuscripta Math.},
  volume  = {161},
  year    = {2020},
  number  = {1--2},
  pages   = {109--124},
  doi     = {10.1007/s00229-018-1086-0},
  note    = {\href{https://doi.org/10.1007/s00229-018-1086-0}{doi:10.1007/s00229-018-1086-0}}
}

@article{Flo23,
  author  = {Floccari, Salvatore},
  title   = {On the motive of {O'Grady's} six-dimensional hyper-{K{\"a}hler} varieties},
  journal = {{\'E}pijournal G{\'e}om. Alg{\'e}brique},
  volume  = {7},
  year    = {2023},
  pages   = {Article No. 4},
  doi     = {10.46298/epiga.2022.9758},
  note    = {\href{https://doi.org/10.46298/epiga.2022.9758}{doi:10.46298/epiga.2022.9758}}
}

@article{FTV,
  author  = {Fu, Lie and Tian, Zhiyu and Vial, Charles},
  title   = {Motivic hyper-{K{\"a}hler} resolution conjecture, {I}: Generalized {Kummer} varieties},
  journal = {Geom. Topol.},
  volume  = {23},
  year    = {2019},
  number  = {1},
  pages   = {427--492},
  doi     = {10.2140/gt.2019.23.427},
  note    = {\href{https://doi.org/10.2140/gt.2019.23.427}{doi:10.2140/gt.2019.23.427}}
}

@article{HNW,
  author  = {Huybrechts, Daniel and Nieper-Wisskirchen, Marc},
  title   = {Remarks on derived equivalences of {Ricci}-flat manifolds},
  journal = {Math. Z.},
  volume  = {267},
  year    = {2011},
  number  = {3--4},
  pages   = {939--963},
  doi     = {10.1007/s00209-009-0655-z},
  note    = {\href{https://doi.org/10.1007/s00209-009-0655-z}{doi:10.1007/s00209-009-0655-z}}
}

@article{Kim,
  author  = {Kimura, Shun-Ichi},
  title   = {Chow groups are finite dimensional, in some sense},
  journal = {Math. Ann.},
  volume  = {331},
  year    = {2005},
  number  = {1},
  pages   = {173--201},
  doi     = {10.1007/s00208-004-0577-3},
  note    = {\href{https://doi.org/10.1007/s00208-004-0577-3}{doi:10.1007/s00208-004-0577-3}}
}

@misc{MSY,
  author       = {Maulik, Davesh and Shen, Junliang and Yin, Qizheng},
  title        = {On the {Orlov} conjecture for hyper-{K{\"a}hler} varieties via hyperholomorphic bundles},
  howpublished = {Preprint},
  year         = {2026},
  eprint       = {2601.20289},
  archiveprefix = {arXiv},
  note         = {\href{https://arxiv.org/abs/2601.20289}{arXiv:2601.20289}}
}

@misc{MTY,
  author       = {Ma, Shihao and Tu, Yuqi and Yang, Song},
  title        = {On a conjecture of {Orlov}},
  howpublished = {Preprint},
  year         = {2026},
  eprint       = {2612.33890},
  archiveprefix = {arXiv},
  note         = {\href{https://arxiv.org/abs/2612.33890}{arXiv:2612.33890}}
}

@article{Orl05,
  author  = {Orlov, Dmitri O.},
  title   = {Derived categories of coherent sheaves and motives},
  journal = {Russian Math. Surveys},
  volume  = {60},
  year    = {2005},
  number  = {6},
  pages   = {1242--1244},
  doi     = {10.1070/RM2005v060n06ABEH004292},
  eprint  = {math/0512620},
  archiveprefix = {arXiv},
  note    = {\href{https://doi.org/10.1070/RM2005v060n06ABEH004292}{doi:10.1070/RM2005v060n06ABEH004292}; \href{https://arxiv.org/abs/math/0512620v2}{arXiv:math/0512620v2}}
}

@article{Tae23,
  author  = {Taelman, Lenny},
  title   = {Derived equivalences of hyperk{\"a}hler varieties},
  journal = {Geom. Topol.},
  volume  = {27},
  year    = {2023},
  number  = {7},
  pages   = {2649--2693},
  doi     = {10.2140/gt.2023.27.2649},
  eprint  = {1906.08081},
  archiveprefix = {arXiv},
  note    = {\href{https://doi.org/10.2140/gt.2023.27.2649}{doi:10.2140/gt.2023.27.2649}; \href{https://arxiv.org/abs/1906.08081}{arXiv:1906.08081}}
}

@article{Xu,
  author  = {Xu, Ze},
  title   = {Algebraic cycles on a generalized {Kummer} variety},
  journal = {Int. Math. Res. Not. IMRN},
  year    = {2018},
  number  = {3},
  pages   = {932--948},
  doi     = {10.1093/imrn/rnw266},
  eprint  = {1506.04297},
  archiveprefix = {arXiv},
  note    = {\href{https://doi.org/10.1093/imrn/rnw266}{doi:10.1093/imrn/rnw266}; \href{https://arxiv.org/abs/1506.04297}{arXiv:1506.04297}}
}

\end{document}